\documentclass[11pt]{article}
\usepackage[letterpaper,top=1.08in,bottom=1.02in,left=1.11in,right=1.11in,headheight=15pt,headsep=18pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{164961}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Exact diameters for two families of Cayley graphs of the symmetric group},pdfauthor={ethduke}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\ind}[1]{\left[\,#1\,\right]}
\newcommand{\cx}{\mathcal C}
\newcommand{\ex}{\mathcal E}
\newcommand{\dc}{D_{\cx}}
\newcommand{\de}{D_{\ex}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\repo}[2]{\href{https://github.com/ethduke/settled-conjectures/blob/v1.8.0/smolensky-2610.08385/#1.lean}{\code{#2}}}
\makeatletter
\def\ps@articlehead{\def\@oddhead{\small\color{ink}\sffamily
  Cayley graph diameters in the symmetric group\hfil\thepage}
  \let\@evenhead\@oddhead\def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\begin{document}
\thispagestyle{empty}
\begin{center}
{\small\sffamily\color{ink} ALGEBRAIC COMBINATORICS \quad / \quad PREPRINT}\par
\vspace{12pt}
{\LARGE\bfseries Exact diameters for two families of\\[3pt]
Cayley graphs of the symmetric group\par}
\vspace{11pt}
{\large ethduke}\par
\smallskip
{\small First posted on \href{https://www.alphaxiv.org/abs/2612.cayley-graph-diameters-symmetric-group}{alphaXiv:2612.cayley-graph-diameters-symmetric-group} on 23 December 2026.}
\end{center}
\begin{abstract}
We determine two Cayley graph diameters proposed by Smolensky.
For permutations moving exactly $k$ letters, $n\ge k\ge4$, the diameter
is $\lceil n/(k-1)\rceil$ plus one precisely when $k$ is odd and $n$ is
an odd multiple of $k-1$. This reverses the parity cases in the v1
conjecture. At these exceptional degrees the farthest permutations are
exactly the fixed-point-free involutions. For single cycles of length
at most $k$ we determine the word length of every permutation by
partitioning its disjoint cycles. We deduce a diameter formula valid
for all $n,k\ge4$, including the four conjectured cases $5\le k\le8$.
Both diameter formulas have machine-checked proofs in Lean~4.
\end{abstract}

\section{Two restrictions on a move}
Consider a permutation of twelve letters. If each move must change
exactly five letters, three moves suffice except when the permutation
consists of six disjoint swaps. In that case four moves are necessary
and sufficient. The obstruction involves both the overlap of the move
supports and the sign of their product.

For $p\in S_n$ let $\supp p=\{i:p(i)\ne i\}$ and $m(p)=|\supp p|$.
We study the two inverse-closed sets
\[
 \ex_{n,k}=\{g\in S_n:m(g)=k\},\qquad
 \cx_{n,k}=\{g\in S_n:g\text{ is a single cycle of length }2,\ldots,k\}.
\]
A move in $\ex_{n,k}$ may have several disjoint cycles. For a set $G$
of moves let $\ell_G(p)$ be the least number of factors from $G$ with
product $p$, with the empty word allowed. The diameter is the maximum
of this length. Write $\de(n,k)$ and $\dc(n,k)$ for the two diameters.
Products act from right to left, and $[P]$ is one if $P$ holds and
zero otherwise.

\begin{theorem}\label{thm:exact}
For $n\ge k\ge4$ and $r=k-1$,
\[
 \de(n,k)=\ceil{n/r}+\ind{k\text{ odd and }n\equiv r\pmod{2r}} .
\]
More precisely, let $d\ge2$ and $m(p)\le dr$. Then $\ell_{\ex_{n,k}}(p)\le d$
except when $k,d$ are odd and $p$ is a product of disjoint transpositions
moving exactly $dr$ letters. In this case the length is $d+1$.
\end{theorem}

\newpage
\begin{theorem}\label{thm:cycles}
Let $n,k\ge4$. Put $h=\lfloor2k/3\rfloor$, $M=n-[3\nmid k]$
and $q=\lceil M/h\rceil$. Then
\[
 \dc(n,k)=\max\bigl\{2,\ q+\ind{k\not\equiv1\pmod3,\ q\text{ odd},\ qh=M}\bigr\}.
\]
\end{theorem}

Brackets with several conditions denote their conjunction.
Theorem~\ref{thm:metric} gives individual lengths for every $k\ge2$.
For fixed $k$ the diameters grow as $n/(k-1)$ and $n/h$.
The first denominator comes from transposition rank. The second
reflects the weight of a swap, three units on two letters.

\subsection*{Relation to earlier work}
Smolensky proves eventual quasipolynomiality for fixed cycle types and
finite unions of them \cite{smol}. Section~3 of that paper gives
conjectural formulas for individual families. In the exact-support
case, the display in version~1 assigns the correction to even $k$.
The entries of Table~2 at $(n,k)=(9,4)$ and $(12,5)$ are respectively
$3$ and $4$, whereas the display gives $4$ and $3$. The first
discrepancy already has a Lean proof in \code{ExplicitDiameters.lean}
\cite{archive}. Theorem~\ref{thm:exact} explains both.

The graph for $\ex_{n,k}$ is the $(n-k)$-point fixing graph
\cite{wong,ebra}. For moves on \emph{at most} $k$ letters,
Subercaseaux \cite[Lemma~14]{sub} gives the upper bound
$\lceil(n-1)/(k-1)\rceil$ for $2\le k\le n$. An $n$-cycle attains it
since it needs $n-1$ swaps and each move needs at most $k-1$.

For $\cx_{n,k}$, Cicirello \cite[Sections 3.2.3 and 3.3.1]{cic}
gives diameters through $k=4$ and an estimate for $k\ge5$.
Our block formula accounts for cycles that share moves.
Herzog and Reid \cite{hr} study minimum length with all factors
of one fixed cycle length. Kishnani, Kundu and Mishra \cite{kkm}
determine related thresholds for covering $A_n$ by powers of a
single cycle class. Here the lengths may vary within a word and
both signs of the target occur.

\section{A common splitting lemma}
Write $c(p)$ for the number of nontrivial cycles and $W(p)=m(p)+c(p)$.
We will use the following special case of the two-cycle factorization
problem studied in \cite{hkl}. We include the construction to control
the ambient support.
\begin{lemma}\label{lem:split}
Let $p\ne1$, $m=m(p)$ and $c=c(p)$. For $c\le t\le m$, one can
write $p=ab$ with cycles of lengths $t$ and $m+c-t$ on the moved
letters of $p$. A length-one cycle denotes the identity with a
distinguished letter.
\end{lemma}
\begin{proof}
Choose a pivot $z_i$ in each cycle and write
$(z_i,A_i,B_i)=(z_i,B_i)(z_i,A_i)$ for consecutive lists $A_i,B_i$.
Choose the cuts with $\sum_i |B_i|=t-c$. This is possible since
the total list length is $m-c$ and each list admits every cut.
Let $U,V$ be the products of the left and right pieces. With
$Q=(z_1,\ldots,z_c)$ take $a=UQ$ and $b=Q^{-1}V$. In $a$, each
arrival at a pivot along $Q$ inserts its $B_i$ list. In $b$, one
traverses $A_i$ before continuing along $Q^{-1}$. This gives the
claimed lengths and $ab=UV=p$.
\end{proof}

\newpage
\section{Two moves of exact support}
Fix $n\ge k\ge4$ and put $r=k-1$. We first show how to enlarge a
factor while leaving both the product and the other support unchanged.

\begin{lemma}\label{lem:grow}
Suppose $p=ab$, $A=\supp a$, $B=\supp b$, $|A|=k$ and $|B|<k$.
If $B\subseteq A$, one can increase $|B|$ within $A$. If $B$ meets
both $A$ and its complement, one can add exactly one letter of
$A\setminus B$ to $B$. In each case $A$ remains the first support.
\end{lemma}
\begin{proof}
Take $x\in A\setminus B$. For $y\in A$ distinct from $x$ and both
its neighbours $a(x),a^{-1}(x)$, replace $(a,b)$ by
$(a\cdot(x\,y),(x\,y)\cdot b)$. The first factor still moves all of $A$.
The second has support $B\cup\{x,y\}$, since $b$ fixes $x$. If
$B\subseteq A$, such a $y$ exists because $k\ge4$.

Otherwise put $X=A\setminus B$ and $Y=A\cap B$. We are done if
some $x\in X$ and $y\in Y$ are nonadjacent in $a$. In the remaining
case every cross pair is adjacent. Each vertex has at most two
neighbours, so $|X|,|Y|\le2$. Since $|A|\ge4$, we have $|X|=|Y|=2$ and $a$ is an alternating $4$-cycle on
$X,Y$. Now $|B|=3$. Let $t$ be the unique point of $B$ outside $A$,
put $y=b(t)$, let $z$ be the other point of $Y$, and set $x=a(y)$.
Use
\[
 a'=a(x\,y)(x\,z),\qquad b'=(x\,z)(x\,y)b .
\]
Since $a(y)=x$, right multiplication by $(x\,y)$ removes $x$ from the support of $a$,
and the next restores it. On the other side $(x\,y)b$ adds $x$,
sends $x$ to $y$, and does not send $z$ to $x$ since $b(z)\ne y$.
Thus the last swap preserves $B\cup\{x\}$.
\end{proof}

\begin{proposition}\label{prop:two}
If $m(p)\le2r$ then $\ell_{\ex_{n,k}}(p)\le2$.
\end{proposition}
\begin{proof}
Write $m=m(p)$ and $c=c(p)$. For $m\le k$ this also follows
from Li and Lin's derangement graph result \cite[Prop.~2.1]{ll}
on any $k$ letters containing $\supp p$. In particular they give
$\de(k,k)=2$. For a direct proof take a $k$-cycle $a$ on those
letters and put $b=a^{-1}p$. Apply
Lemma~\ref{lem:grow} until $m(b)=k$.

Suppose $m>k$ and let $s=2k-m\ge2$. If $c<s$, use
Lemma~\ref{lem:split} with $t=k$. The second length $m+c-k$
lies between $2$ and $k-1$. The supports cover $\supp p$ and are
contained in it, so their intersection has size $c$. The second
support also meets the complement of the first. Repeatedly apply
Lemma~\ref{lem:grow}.

If $c\ge s$, start with budgets $u=v=k$. While more than $s$ cycles
remain, assign a shortest cycle, of length $L$, to the larger budget
and subtract $L$ from it. Both budgets stay at least $s$. Indeed, for
remaining support size $M'$ we have $u+v=M'+s$ and
$M'\ge(s+1)L\ge s+2L$, since $s,L\ge2$. With $s$ cycles left,
$u+v=M'+s$ and $s\le u,v\le M'$. Apply Lemma~\ref{lem:split}
with $t=u$ to their product. Reinsert the assigned whole cycles in
their respective factors to obtain supports of size $k$.
\end{proof}

\newpage
\section{The exact-support upper bound}
We prove the upper bound of Theorem~\ref{thm:exact} by induction on
$d$, excluding the stated exception. Proposition~\ref{prop:two}
handles $m=m(p)\le2r$. Suppose $2r<m\le dr$.

\paragraph{Removing one move.}
In an ordering of the cycles, take whole cycles up to the first
one that brings the total to at least $k$. If the preceding total
is $s<r$, take $b=k-s$ letters of this last cycle using
\[
 (x_1,\ldots,x_L)=(x_1,\ldots,x_b)(x_b,\ldots,x_L).
\]
The first piece together with the preceding cycles moves exactly $k$
letters. The remainder loses at least $r$ moved letters, and at most
one of its cycles is new. This includes the case $b=L$.

If the procedure fails, the total just before the last cycle is $r$.
Suppose a cycle of length $a$ on the left of this break and one of
length $b$ on the right have unequal lengths. Put them next to the
break on their respective sides and interchange them. For $b>a$ we
now reach $k$ in the $b$-cycle, with gap $a+1$. For $b<a$ we reach
it in the $a$-cycle, with gap $a-b+1$. Thus failure in every order
forces a common cycle length $L$ dividing $r$.

When the removal succeeds, use induction with $d-1$ moves. The only
difficulty is an exceptional remainder. Then $d$ is even, $d\ge4$,
and the remainder consists of $(d-1)r/2$ swaps. At most one arose
from a cut. Hence $p$ already had at least $(d-1)r/2-1\ge r$ swaps.
Remove $r$ of these instead, using two moves by
Proposition~\ref{prop:two}. The remaining budget $d-2$ is even, so
induction applies.

\paragraph{Cycles of one length.}
Write $r=qL$. If $d\ge4$, remove $2q$ whole cycles in two moves.
An exceptional remainder at $d-2$ would imply $L=2$ and $m=dr$,
making $p$ itself exceptional.

It remains to treat $d=3$. For $m<3r$, write $p=uv$ with $u$
the product of $q$ cycles and $v$ the product of the rest. Choose
$x\in\supp u$, $z\in\supp v$. In $p=(u(x\,z))((x\,z)v)$ the first
factor moves $r+1$ letters and the second moves $m-r+1\le2r$.
Use Proposition~\ref{prop:two} again.

For $m=3r$, the excluded case rules out $L=2$, since then $r$
would be even and $k$ odd. Reserve three cycles
$A,B,C$ and distribute the other $3(q-1)$ equally among three moves.
Split $A,B,C$ into two factors each, with ordered lengths
$(2,L-1),(L-1,2),(2,L-1)$ respectively. Writing $A=A_1A_2$ and
similarly for $B,C$, group the reserved pieces as
\[
                 (A_1B_1)(A_2C_1)(B_2C_2).
\]
Pieces from distinct original cycles commute. Each move now has
support $(q-1)L+L+1=k$. This completes the induction.

\newpage
\section{Two obstructions for exact support}
\subsection*{Why a matching can require an extra move}
Suppose $d$ and $k$ are odd and $p$ consists of disjoint swaps
moving $dr$ letters. Assume a factorization with $j\le d$ moves.
A letter occurring in exactly one move support is \emph{private}.
A letter occurring in two or more is \emph{shared}.

Write $p=AgB$ around any one move $g$. If $g$ sends a private
letter $x$ to a private letter $y$, then $p(x)=y$ and $p(y)=x$.
Since $A,B$ fix $x,y$, we have $g(y)=x$. Thus the private letters
of $g$ form internal pairs, apart from those sent to shared letters.
There are at most as many of these remaining private letters as
shared letters in $g$.

Every move contains at least two shared letters. With none, odd $k$
would be impossible. With one, the even number of private letters
would force them all into pairs, leaving the shared letter fixed.
Let $U$ be the union of all move supports and $I$ the number of
incidences of shared letters with moves. A letter of multiplicity
$h\ge2$ contributes $h\le2(h-1)$ incidences. Consequently
\[
  2j\le I\le 2(jk-|U|)\le2(jk-dr)\le2j .
\]
Equality forces $j=d$ and precisely two shared letters per move.
Of the $k-2$ private letters in each move, exactly one lies outside
the internal pairs. The remaining three letters form a $3$-cycle.
The product has sign $(-1)^{d(k-3)/2}$, whereas $p$ has sign
$(-1)^{d(k-1)/2}$. The exponents differ by the odd integer $d$.
This contradiction proves the lower bound, and the upper bound with
budget $d+1$ gives equality.

\subsection*{Why the general ceiling is necessary}
For $d\ge2$ and $n>dr$, take disjoint cycles of lengths $n-r$
and $r$. Transposition length equals rank $m-c$, since each swap
changes the number of cycles by one and an $L$-cycle uses $L-1$
swaps. Our example has rank $n-2\ge dr-1$. Each move has rank at
most $r$, so a word of at most $d$ moves must use exactly $d$.
The sum of their ranks lies between $n-2$ and $dr$. It has the
parity of $n-2$ by the sign, so it equals $n-2$. Thus all moves
are $k$-cycles except possibly one with two nontrivial cycles.

Expand the constituent cycles into minimal words in swaps.
Every swap merges two cycles, since the total length equals the
final rank. Thus each constituent cycle lies in one final cycle.
No $k$-cycle fits in the final $r$-cycle. A move with two cycles
would have to induce that $r$-cycle alone. Neither constituent can
have length $r$, since their lengths sum to $r+1$ and each is at
least two.

Finally, a swap cannot be one exact move. With $q=\lceil n/r\rceil$,
the preceding argument at budget $q-1$ gives the lower bound $q$
when $q>2$. The matching obstruction adds one exactly when $k,q$
are odd and $n=qr$. Section~4 supplies the corresponding upper
bounds, proving Theorem~\ref{thm:exact}.

\newpage
\section{Word length for bounded cycles}
Now a move is a single cycle of length between $2$ and $k$, where
$k\ge2$. For a nonempty block $B$ of disjoint nontrivial cycles set
\[
 w(B)=\sum_{\gamma\in B}(|\gamma|+1).
\]
Here $|\gamma|$ denotes cycle length. Define the cost of $B$ by
\[
 b_k(B)=
 \begin{cases}
  1 &\text{if $B$ consists of one cycle of length at most $k$},\\
  \max\bigl\{2,\ceil{(w(B)-2)/(k-1)}\bigr\} &\text{otherwise}.
 \end{cases}
\]
Distinct cycles of the same length may occur in the same block.
\begin{theorem}\label{thm:metric}
For every $p\in S_n$,
\[
 \ell_{\cx_{n,k}}(p)=\min_{\mathcal P}\ \sum_{B\in\mathcal P}b_k(B),
\]
where $\mathcal P$ ranges over partitions of the nontrivial cycles
of $p$. The empty partition has cost zero.
\end{theorem}

\begin{proof}
First we show that $W(p)\le d(k-1)+2$ suffices for $d$ moves whenever
$d\ge2$. If $W(p)\le2k$, Lemma~\ref{lem:split} with
$t=\lfloor W(p)/2\rfloor$ gives two factors of length at most $k$.
Here $c(p)\le t\le m(p)$. Omit any singleton factor and handle the
identity by the empty word.

For induction let $d\ge3$ and $W(p)>2k$, so $m(p)>k$. Take whole
cycles and at most one initial segment of the next cycle until
exactly $k$ letters have been taken. Concatenate these $j$ nonempty
lists into a $k$-cycle $F$. In $F^{-1}p$ every selected letter
except the last of each list becomes fixed. From each last letter
the product follows any unselected tail and then goes to the last
letter of the preceding list in cyclic order. Thus the $j$ cycles
leave at most one nontrivial cycle. The weight drops by at least
$(k-j)+(j-1)=k-1$. Induction finishes the construction, which
applied block by block proves the upper bound.

For the lower bound take any word and form the orbits of the group
generated by its factors. Each factor acts on just one orbit. On an
orbit of size $s$ carrying $u$ factors let the product have $b$ cycles
including fixed points. Expand each factor of length $L$ as $L-1$
swaps forming a tree. The union is connected on this orbit. At least
$s-1$ swaps join previously disconnected components and hence merge
cycles. Merges minus splits equal $s-b$. The total number of swaps
is therefore at least $s+b-2$, the transitive factorization bound
of \cite[Eq.~(1)]{irv}. It is at most $u(k-1)$. Smolensky uses
the same component count for products of uniform cycle type
\cite[Lemma~2]{smol}.

Group the nontrivial cycles on each orbit into a block and discard
empty blocks. Each weight is at most $s+b\le u(k-1)+2$. If $u=1$,
the orbit carries a single allowed cycle. Thus each block costs at
most the number of factors on its orbit. Summing proves the claim.
\end{proof}

For example, three disjoint swaps cost three separately but have
combined weight nine. At $k=5$ the optimal cost is two, realized by
\[
 (1\,2)(3\,4)(5\,6)=(1\,4\,3\,5\,2)(1\,5\,6\,3).
\]

\newpage
\section{The bounded-cycle diameter}
Let $k\ge4$ and $h=\lfloor2k/3\rfloor$. For a budget $d\ge2$ define
\[
 B_k(d)=hd+[3\nmid k]-[k\not\equiv1\pmod3]\,[d\text{ odd}].
\]
We show that every permutation moving at most $B_k(d)$ letters costs
at most $d$ moves and that some permutation on $B_k(d)+1$ letters
costs more, even with extra fixed letters.

\paragraph{Upper bound.}
For $d=2,3$, substitution in the three residue classes gives
$\lfloor3B_k(d)/2\rfloor\le d(k-1)+2$. Use
$W(p)\le\lfloor3m(p)/2\rfloor$ and the construction in
Theorem~\ref{thm:metric}. For $d\ge4$ we have
$B_k(d)=B_k(d-2)+2h$. If $m(p)\le2h+1$, use $B_k(3)\ge2h+1$.
Otherwise we will remove at least $2h$ letters in two moves.

Order the nontrivial cycles by decreasing length. Stop when their
total first reaches or exceeds $2h$. At equality, the cycles taken
have weight at most $3h\le2k$. On an overshoot let the earlier $j$
cycles have total length $s<2h$. Take them together with an initial
cycle of length $2h-s+1$ from the last cycle, as in Section~4.
This removes at least $2h$ letters and costs weight $2h+j+2$.
Since $j\le h-1$, this is at most $2k$ except possibly if $3\mid k$
and $j=h-1$. In that case $h\ge4$ and the earlier $h-1$ cycles have
total length at most $2h-1$. They are all swaps except possibly one
$3$-cycle. By the ordering all later cycles are swaps. As
$m(p)\ge2h+2$, there are at least $h$ swaps. Take $h$ of them instead,
of weight $3h=2k$. In all cases induction applies to the remainder.

\paragraph{Sharpness.}
Use Theorem~\ref{thm:metric}. A block of $t$ swaps costing $u\ge2$
satisfies $3t\le u(k-1)+2$. For $u=1$ it has $t=1$. The following
witnesses use disjoint cycles on $B_k(d)+1$ letters.

\smallskip
\noindent\emph{Case $k=3a+1$.} Take $ad+1$ swaps. Each block has
$t\le au$ by integrality, so the total cost exceeds $d$.

\smallskip
\noindent\emph{Case $k=3a+2$.} Take $\lfloor hd/2\rfloor+1$ swaps.
For $u\ge2$, $t\le au+\lfloor(u+2)/3\rfloor\le au+\lfloor u/2\rfloor$.
This last bound holds for $u=1$ as well. Summing gives at most
$ad+\lfloor d/2\rfloor=\lfloor hd/2\rfloor$ swaps in $d$ moves.

\smallskip
\noindent\emph{Case $k=3a$, $d$ odd.} Take $ad$ swaps. Here $a\ge2$,
$t\le au$, and the inequality is strict for odd $u$, including $u=1$.
Equality in the total would require cost exactly $d$ with every block
cost even.

\smallskip
\noindent\emph{Case $k=3a$, $d$ even.} Take one $3$-cycle and $ad-1$
swaps. Their total weight is $kd+1$. Each block has weight at most
$ku$, since $u(k-1)+2\le ku$ for $u\ge2$ and a single cycle here
has weight at most four. Thus cost $d$ is impossible.

\newpage
\paragraph{Inverting the bound.}
For $n\ge4$ two disjoint transpositions give a lower bound of two.
The diameter is therefore the least $d\ge2$ with $n\le B_k(d)$.
With $M$ and $q$ as in Theorem~\ref{thm:cycles}, the inequality reads
\[
 M\le hd-[k\not\equiv1\pmod3]\,[d\text{ odd}].
\]
The least integer satisfying $M\le hd$ is $q$. It fails the stronger inequality precisely when
$q$ is odd, $k\not\equiv1\pmod3$ and $qh=M$. Increasing $q$ by one
then suffices. Taking the maximum with two proves
Theorem~\ref{thm:cycles}.

\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
$k$ & $\dc(n,k)$ for $n\ge k$ & First degree with diameter $3$\\
\midrule
5 & $\lceil(n-1)/3\rceil+[n\equiv4\pmod6]$ & 8\\
6 & $\lceil n/4\rceil+[n\equiv4\pmod8]$ & 9\\
7 & $\lceil(n-1)/4\rceil$ & 10\\
8 & $\lceil(n-1)/5\rceil+[n\equiv6\pmod{10}]$ & 12\\
\bottomrule
\end{tabular}
\end{center}
These are the four specializations of \cite[Section~3]{smol}.
As an example beyond the table above, let $k=9$. The diameter
increases from two to three at $n=13$. Six disjoint swaps have
weight $18$ and take just two moves. A $3$-cycle and five disjoint
swaps have weight $19$, giving precisely the obstruction for even
budget in the last case of the proof.

As a numerical check, we compared the formulas with the two sets
of rows of Table~2 of \cite{smol} for $4\le k\le8$ and
$\max(6,k)\le n\le42$. All 182 entries for each family agree.
The proofs above apply independently of this finite check.

\section{Formal verification and scope}
In the archive \cite{archive}, word length is the infimum of the
set of exact word lengths. The diameter predicate requires universal
reachability, an upper bound and a witness attaining it.

\paragraph{Exact support.}
The diameter formula is \code{supp\_diameter} in
\repo{ExactSupport}{ExactSupport.lean}. The sharper statements are
\code{support\_boundary} and \code{exception\_distance}. At $n=dr$ with $k,d$ odd, the exception
means full support and all cycle lengths two, giving precisely the
farthest elements. The formal proof counts private letters twice
and shared letters once. For the two-cycle witness it uses a rank
inequality for swaps crossing the support of the $r$-cycle.

\paragraph{Bounded cycles.}
\repo{BoundedCycles}{BoundedCycles.lean} proves
\code{word\_metric}, \code{bounded\_cycle\_diameter} and
\code{closed\_diameter}. The first minimizes budgets for disjoint
products. By uniqueness of disjoint cycle decomposition, each
nonidentity factor groups whole cycles, and any partition gives
such a product. Identity factors can be dropped. A block admits
budget one exactly for a generator, and budget $u\ge2$ exactly
when $w(B)\le u(k-1)+2$. Minimizing each budget gives $b_k(B)$.
Lean merges overlapping supports using a weight inequality where
Section~6 uses orbits.

The earlier \repo{ExplicitDiameters}{ExplicitDiameters.lean} treats the
third family in \cite[Section~3]{smol}. For involutions with at most
$k$ disjoint swaps, $n\ge3$ and $k\ge1$, the diameter is
$\max\{2,\lceil(n-1)/k\rceil\}$. This result concerns a separate
generating set and is not needed for either proof here.

\newpage
\subsection*{Reproduction}
The software archive is version \code{v1.8.0}, DOI
\doi{10.5281/zenodo.25294657}. Use Lean 4.33.1 in a Lake project
with Mathlib at commit
\code{0df444a360eaa60ab8c11dca51a86af692955474}.
With \code{dir} pointing to the extracted \code{smolensky-2610.08385}
directory, run
\begin{verbatim}
lake env lean "$dir/ExplicitDiameters.lean"
lake env lean "$dir/ExactSupport.lean"
lake env lean "$dir/BoundedCycles.lean"
\end{verbatim}
For the two main files the axiom reports contain exactly
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The released files include the reports in \code{axioms.txt}.
Kernel checking certifies the formal propositions. The correspondence
to the conjectures, the exposition and the literature review remain
open to independent scrutiny.

\subsection*{Contributions and AI disclosure}
The author selected the questions and directed the investigation.
OpenAI Codex developed the mathematical arguments for the two
families, wrote the Lean proofs using earlier repository lemmas,
carried out computational tests and drafted this manuscript. The
authoring process included compilation of the proofs and verification
of the released archive. No independent human review is claimed.

\end{document}